\documentclass[11pt,letterpaper]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[left=1.08in,right=1.08in,top=0.98in,bottom=0.98in,headheight=15pt,headsep=15pt]{geometry}
\usepackage{graphicx,xcolor,fancyhdr,placeins}
\usepackage[font=small,labelfont=bf,labelsep=period,justification=raggedright,singlelinecheck=false]{caption}
\definecolor{ruleink}{HTML}{52616B}
\usepackage[hidelinks]{hyperref}
\pdftrailerid{}
\hypersetup{pdftitle={Recovering a closed manifold from one integrated polynomial of a free field},pdfauthor={Mark Gladden - Astra 6.2}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\R}{\mathbb R}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\id}{\mathrm{Id}}

\newcommand{\conf}{\operatorname{Conf}}

\allowdisplaybreaks[1]
\title{Recovering a closed manifold from one integrated polynomial of a free field}
\author{Mark Gladden - Astra 6.2\\[-1pt]{\small EQP.ai research laboratory}}
\date{}
\makeatletter
\renewcommand\@maketitle{%
  \noindent\parbox{\textwidth}{\raggedright\LARGE\bfseries \@title\par}\par
  \vspace{0.85em}\noindent{\large\begin{tabular}[t]{@{}l@{}}\@author\end{tabular}}\par
  \vspace{0.8em}\noindent{\color{ruleink}\rule{\textwidth}{0.5pt}}\par}
\makeatother
\renewenvironment{abstract}{\vspace{.35em}\noindent{\small\bfseries Abstract.}\ \small\ignorespaces}{\par\vspace{.4em}}
\begin{document}
\maketitle
\begin{abstract}
A detector integrates a local Wick polynomial of a massive free scalar over an unobserved connected closed Riemannian manifold. Its degree is known and at least three. All coefficient functions are unknown; the leading coefficient can change sign or vanish on an open set, but not identically. Exact correlations at distinct points of external Euclidean three-space, at all orders, determine the manifold up to isometry, the positive mass and the total offset. They determine the coefficients up to the same isometry and one common field reversal. A pair collision in connected correlations produces a quadratic term weighted by the square of the leading coefficient, together with a linear residue. The quadratic weight defines a positive definite form on each eigenspace. For each pair of models, a generic dilation ray separates their distinct matrices of total edge frequencies. At each rate the inverse power of the dilation parameter distinguishes a simple graph from parallel-edge competitors. The resulting tensors determine local spectral data on the open set where the leading coefficient is nonzero. An existing local spectral uniqueness theorem extends the resulting local map to a global isometry. A cap-supported detector on the round sphere shows why the block inversions in this argument cannot be uniformly well conditioned.
\end{abstract}

\section{An inverse problem with no internal resolution}

A scalar field depends on an external position \(x\) and an internal point \(y\). If one integrates the field in \(y\) and then cubes the answer, only the constant internal mode is involved. Cubing \emph{before} integration changes the experiment. Three different modes now meet at the same unobserved point. Can one recover the space on which these modes live if their couplings, their frequencies and even the spatial response of the detector are unknown?

Consider the circle and a detector with cubic coefficient \(h(\theta)=\sin\theta\). The integral of \(h\) vanishes. In fact, for \emph{every} Laplace eigenspace \(E\), multiplication by \(h\) followed by projection back to \(E\) is zero. Thus a procedure looking only for a diagonal same-frequency cubic coupling with one constant leg would miss the entire spectrum. The square \(h^2\) behaves differently. On the span of the first sine and cosine, its compression has eigenvalues \(1/4\) and \(3/4\). Our detector has no selectable quadratic channel with this weight. The first step is to derive one from its correlations without discarding a lower-degree term that the same limit produces.

\subsection{The experiment and its equivalence relation}
Let \(M\) be a connected closed smooth Riemannian manifold of dimension \(d\ge1\), with its Riemannian volume \(dy\), total volume \(V_M\) and nonnegative scalar Laplacian \(\Delta\). Let \(e_i\) be a real orthonormal eigenbasis in \(L^2(M,dy)\), with repeated eigenvalues \(\lambda_i\), and choose \(e_0=V_M^{-1/2}\). The mass \(m>0\) includes no unknown overall covariance factor. In the canonical normalization the covariance at external separation \(r>0\) is
\begin{equation}\label{eq:cov}
 C_r(y,z)=\frac{1}{4\pi r}\sum_{i\ge0} e^{-r\mu_i}e_i(y)e_i(z),
 \qquad \mu_i=(m^2+\lambda_i)^{1/2}.
\end{equation}
The experiment observes one scalar at each external position,
\begin{equation}\label{eq:O}
 O(x)=c+\int_M\sum_{k=1}^{p} h_k(y)\,{:}\phi(x,y)^k{:}\,dy .
\end{equation}
Here \(p\) is a known finite integer, \(h_k\in C^\infty(M,\R)\), and \(h_p\not\equiv0\). No sign, integral, lower bound or known support is prescribed for \(h_p\). The real number \(c\) is an offset. All variables and eigenspace maps below are real.

The data at order \(n\) are the function
\(G_n(x_1,\ldots,x_n)=\langle O(x_1)\cdots O(x_n)\rangle\) on the ordered configurations of distinct points of \(\R^3\). Precisely, use Gaussian Wick pairings with kernel \eqref{eq:cov} and no pairing within an insertion, then integrate the internal position at each insertion. For the general Wick-polynomial rule excluding internal contractions, see Lukkarinen and Marcozzi \cite[Proposition~3.8]{LM}. This definition at separated external points suffices in every internal dimension. It does not posit a coincident-point Euclidean Wick polynomial as an ordinary square-integrable random variable. There are no independent sources, spectral filters, local probes or tunable covariances.

\begin{theorem}\label{thm:main}
For two experiments \eqref{eq:cov}--\eqref{eq:O} of the same known degree \(p\ge3\), equality of their separated correlation functions at all orders holds if and only if their masses and offsets agree and there are an isometry \(F:N\longrightarrow M\) and a single sign \(\sigma\in\{1,-1\}\) for which
\[
 h'_k=\sigma^k (h_k\circ F),\qquad 1\le k\le p .
\]
In particular the Laplace eigenvalues, including multiplicities, agree. The manifolds need not be assumed to have the same dimension.
\end{theorem}

For \(p=3\) the coefficient ambiguity is \((h_3,h_2,h_1)\mapsto(-h_3,h_2,-h_1)\) after identifying the spaces. A term \(\int h_0\,dy\) can affect only \(c\), so changes in \(h_0\) of zero integral cannot be detected. The theorem identifies an equivalence class from exact functions. It gives neither an order cutoff nor a precision budget.

\subsection{Prior results and proof strategy}
The multiplication table of Laplace eigenfunctions, with its spectrum and a consistently matched basis, already determines a closed manifold \cite{Schaefer,Schildkraut}; for the formulation using the multiplication algebra and scalar Laplacian, see Connes \cite[Remark~4.3]{Connes}. The role of cubic couplings in recovering internal geometry was discussed by Rabad\'an and Shiu \cite{KK}. Dang expresses the partition function of a weighted Wick square through cycles; for unit weight it determines the Laplace spectrum in dimensions two through four \cite[Proposition~2.2 and Corollary~2.3]{Dang}. Access to resolved couplings, or to an active family of sources as in single-point nonlinear wave inversion \cite{Tzou}, is not part of \eqref{eq:O}.

Assaad recovers individual multigraph contractions, including loops, by choosing finitely many Gaussian covariances according to dimension and degree; the contractions determine the polynomial's orthogonal orbit \cite[Theorem~1.1 and Corollary~2.3]{Assaad}. Young's converse orthogonal Holant theorem recovers a joint real tensor orbit from all closed tensor-network evaluations \cite[Theorem~9]{Young}. Here neither the dimension of any spectral block nor a graph evaluation is supplied. Each measurement sums many graphs and the unknown geometry fixes all accessible covariances. Our reduction from these specific functions to a coherent orbit, and from a possibly vanishing weight to local spectral data, is the point of the result. We do not transport stability estimates from either inverse problem.

We first take a short-distance limit in \emph{connected} correlations. This supplies a derived insertion with quadratic coefficient \(h_p^2\) and a linear residue. We then dilate a separated configuration. Generic Euclidean distances distinguish rational linear forms in the distances \cite[Theorem~B.1]{GGTZ} and the length sums of distinct permutation multigraphs in point-interaction determinants \cite[Theorem~3.2]{AK}. Here the exponential separates the competing matrices of real edge rates. A power of that same parameter distinguishes one edge from several parallel edges carrying the same total rate. Cycles give the sizes of spectral blocks. Subdivided edges in other graphs yield every finite orthogonal contraction, irrespective of the sign of \(h_p\). A weighted multiplication identity identifies an open part of the manifold and all restricted eigenfunctions there. The final global step is Theorem~6.2 of Kurylev, Lassas, Lu and Yamaguchi \cite{KLLY}. Section~\ref{sec:positive} gives a separate route for strictly positive cubic gains using no short-distance limits.

\section{The derived insertion}

The mean gives \(c\). We center \(O\) for the rest of the proof. Write \(\kappa\) for a connected correlation, obtained by the usual moment--cumulant formula. Directly in the Wick expansion, \(\kappa\) retains exactly the graphs connecting all the external vertices.

\begin{lemma}\label{lem:kernel}
For \(j\ge2\), put
\begin{align}
 \alpha_j&=j(d+1)-d,\qquad
 A_d=\frac{\Gamma((d+1)/2)}{4\pi^{(d+3)/2}},\notag\\
 b_{d,j}&=A_d^j\pi^{d/2}
       \frac{\Gamma(\alpha_j/2)}{\Gamma(j(d+1)/2)}. \label{eq:b}
\end{align}
If \(H_r\) tends uniformly to a continuous \(H\) on \(M\times M\), then
\begin{equation}\label{eq:approx}
 r^{\alpha_j}\iint C_r(y,z)^j H_r(y,z)\,dy\,dz
 \;\longrightarrow\; b_{d,j}\int H(y,y)\,dy .
\end{equation}
For a single covariance factor the integral against a bounded \(H_r\) is \(O(r^{-1})\).
\end{lemma}
\begin{proof}
One may view \(C_r\) as the massive Green kernel on \(\R^3\times M\). In heat-kernel notation, with \(K_s\) the heat kernel of \(\Delta\),
\[
 C_r(y,z)=\int_0^\infty (4\pi s)^{-3/2}
 e^{-r^2/(4s)-m^2s}K_s(y,z)\,ds .
\]
This follows by integrating the spectral expansion and the elementary three-dimensional heat kernel. In particular the kernel is positive; its integral in \(z\) is \(e^{-mr}/(4\pi r)\). For \(s\) bounded away from zero the integrand contributes a uniformly bounded term. In a fixed normal neighborhood the local heat parametrix has leading term
\((4\pi s)^{-d/2}\exp[-d_M(y,z)^2/(4s)]u_0(y,z)\) with \(u_0(y,y)=1\). The short-time Gaussian upper bound on a closed manifold and the mass factor give
\[
 0\le C_r(y,z)\le C\bigl[1+(r^2+d_M(y,z)^2)^{-(d+1)/2}\bigr]
 \quad(0<r\le1).
\]
At \(z=\exp_y(rw)\), scaling \(s=r^2t\) in the heat integral gives, locally uniformly for bounded \(w\),
\[
 r^{d+1} C_r(y,\exp_y(rw))
 \longrightarrow A_d(1+|w|^2)^{-(d+1)/2}.
\]
Indeed the rescaled leading integral is
\((4\pi)^{-(d+3)/2}\int_0^\infty t^{-(d+3)/2}
 \exp[-(1+|w|^2)/(4t)]\,dt\).
Its tails are dominated by the same Gaussian estimate. Away from a normal neighborhood the kernel stays bounded. Inside it the rescaled \(j\)th power has integrable majorant a constant times \((1+|w|^2)^{-j(d+1)/2}\), using the uniform normal-coordinate Jacobian bounds. Substitution \(z=\exp_y(rw)\), followed by dominated convergence, proves \eqref{eq:approx}; the integral of that majorant without the constant is the gamma ratio times \(\pi^{d/2}\) in \eqref{eq:b}. The one-edge estimate follows from positivity and the kernel integral.
\end{proof}

The two-point function is a sum over equal Wick degrees on its two ends. Its leading term is
\begin{equation}\label{eq:dim}
 G_2(x,x')\sim p!\,b_{d,p}\,\|h_p\|_2^2\,|x-x'|^{-\alpha_p}.
\end{equation}
Its nonzero coefficient does not equal a known multiple of volume without gain calibration. Its exponent \(\alpha_p=(p-1)d+p\) determines \(d\), hence all normalizations needed for fusion.

\begin{proposition}\label{prop:fusion}
The data determine the mixed separated correlations of \(O\) and the zero-mean derived insertion
\begin{equation}\label{eq:Y}
 Y(x)=\int_M \left\{h_p^2{:}\phi(x,y)^2{:}
       +\frac{2}{p}\,h_ph_{p-1}\phi(x,y)\right\}dy .
\end{equation}
\end{proposition}
\begin{proof}
Keep \(s\ge1\) other insertions \(D_1,\ldots,D_s\) separated from each other and from \(x\). For \(x_\pm=x\pm r\nu/2\), with \(|\nu|=1\), we claim
\begin{equation}\label{eq:fuse}
 \frac{r^{\alpha_{p-1}}}{p\,p!\, b_{d,p-1}}\,
 \kappa\bigl(O(x_+),O(x_-),D_1,\ldots,D_s\bigr)
 \longrightarrow \kappa\bigl(Y(x),D_1,\ldots,D_s\bigr).
\end{equation}
Each contraction between the approaching vertices gives one singular covariance. All other kernels are smooth with uniform derivative bounds and converge with the external centers. Integrating their product against the spectator weights gives an \(H_r\) as in Lemma~\ref{lem:kernel}. A connected graph with spectators cannot have \(p\) contractions across this pair. With \(p-1\) such contractions, a \((p-1,p-1)\) pair would again be an isolated component. Two vertices of degree \(p\) give \(p^2(p-1)!=p\,p!\) choices of contracted legs, leaving two unpaired legs. They must contract with spectator legs, not with each other. At the merged vertex these are the legs of a normal-ordered square. A vertex of degree \(p\) paired to one of degree \(p-1\) leaves one leg and has \(p!\) choices, in either orientation. Collapsing the pair preserves connectivity since it contains an edge. Conversely every connected pairing after collapse lifts by the counted choices, with the two surviving legs at the quadratic vertex distinguished by the original ends. This gives exactly the two weights in \eqref{eq:Y}. Graphs with zero cross edges are bounded, with one they are \(O(r^{-1})\), and with \(2\le j<p-1\) they are \(O(r^{-\alpha_j})\). All disappear after normalization.

Initially take all spectators to be \(O\). For a cumulant of order \(n\ge2\) containing \(k+1\) copies of \(Y\), replace one of those copies by two separated insertions of \(O\). The new cumulant has only \(k\) copies of \(Y\) and at least one spectator. Its pair limit gives the desired cumulant by \eqref{eq:fuse}; the other centers stay apart, so their kernels remain smooth. Induction on \(k\) determines all mixed cumulants of order at least two. There is no need for a simultaneous many-center limit. Both means are known. Partitioning into connected components then gives the mixed moments.
\end{proof}

\section{What a dilated configuration separates}\label{sec:graphs}

Fix a tuple of centered \(O\) and \(Y\) insertions. A graph has a labeled vertex for each insertion, no self-edges and degree \(1,\ldots,p\) at \(O\), or \(1,2\) at \(Y\). On every edge assign a frequency \(\mu_\lambda=(m^2+\lambda)^{1/2}\) and sum its basis index in the eigenspace \(E_\lambda\). At a vertex of rank \(k\) this inserts the tensor
\[
 T_w(f_1,\ldots,f_k)=\int_M w f_1\cdots f_k\,dy ,
\]
with \(w\) the corresponding coefficient of \(O\) or \(Y\). A \emph{contraction} is the scalar obtained by summing the common basis index at the ends of each edge. No choice of basis in an eigenspace changes it.

For external points \(x_v=t z_v\) with distinct \(z_v\), set \(\ell_{vw}=|z_v-z_w|\).
If \(E\) is the number of edges, counted with multiplicity, define the matrix \(W\) by \(W_{vw}=\sum_{e:vw}\mu_{\lambda_e}\). The dependence of a colored graph on \(z,t\) is its Wick multiplicity times its contraction times
\begin{equation}\label{eq:rates}
 (4\pi)^{-E}\left(\prod_{e:vw}\ell_{vw}^{-1}\right)
 t^{-E}e^{-tL_W(z)},\qquad
 L_W(z)=\sum_{v<w}W_{vw}\ell_{vw}.
\end{equation}
In the product over edges each edge contributes one factor for its own endpoints. At fixed \(n\) the number of uncolored graphs is finite. The supremum norms of normalized eigenfunctions are polynomially bounded in \(\mu\) by elliptic regularity and Sobolev embedding, and the eigenvalue counting function has polynomial growth. At separated points exponential decay therefore makes the fully expanded sum absolutely convergent. A bound on \(L_W(z)\) bounds each frequency because \(\min_{v<w}\ell_{vw}>0\). Thus only finitely many matrices occur below a fixed rate even though all spectral colors are allowed.

\begin{lemma}[Simple colored supports]\label{lem:simple}
Equality of the mixed data implies equality of every simple colored graph contraction in the two experiments, with colors indexed by the numerical frequencies. A coefficient requiring a missing frequency is interpreted as zero. The degree at an \(O\) vertex need not be maximal.
\end{lemma}
\begin{proof}
The functions \(\ell_{vw}\) are linearly independent as functions on \(\conf_n(\R^3)\). Indeed, in a putative zero relation let only \(z_v,z_w\) collide, keeping their midpoint and all other points fixed. Along their relative displacement the term \(\ell_{vw}\) has a cusp at zero. Every other distance extends smoothly across that collision. Taking one-sided derivatives in the relative displacement forces the coefficient of that pair to vanish. Repeat for each pair. On this connected configuration space all distances are real analytic. A nonzero difference \(L_W-L_{\widetilde W}\) therefore has zero set of measure zero. The countable union of the sets for distinct matrices of either experiment still has measure zero. Choose a single \(z\) outside it. This comparison does not require knowing either list of frequencies in advance.

At that \(z\) the difference of the two dilated moments is an absolutely convergent discrete exponential series whose coefficients are polynomials in \(t^{-1}\) of bounded degree. If any coefficient were nonzero, there would be a least such rate \(a\) and a least nonzero power \(t^{-k}\) at \(a\). Multiply by \(t^k e^{ta}\) and let \(t\to\infty\). At \(a\) the limit is that nonzero coefficient. Above \(a\) there is a positive rate gap and the absolute summability at any fixed \(t_0>0\) bounds the remainder by a constant times a polynomial in \(t\) times the decaying gap exponential. This contradicts equality. Thus the total coefficient in each \((W,E)\) group agrees at this common \(z\). This does not separate individual multigraphs within a group.

For a matrix \(W\), let \(s(W)=\#\{(v,w):v<w,\ W_{vw}>0\}\). Take \(W\) from a simple graph \(H\) and look at the coefficient of \(t^{-s(W)}\) at its exponential rate. Here \(s(W)=|E(H)|\). All frequencies are strictly positive. Every competitor with the same \(W\) has the very same occupied vertex pairs and at least one edge per pair. Equality \(E=s(W)\) forces exactly one on each and its frequency is the indicated matrix entry. The vertex degree fixes its weight, including at a lower-degree slot. For simple labeled graphs the number of assignments of Wick legs to neighboring edges is \(\prod_v (\deg v)!\). Dividing by this and by the common nonzero distance factors proves the assertion.
\end{proof}

For example, a single edge of frequency \(3\) and two parallel edges of frequencies \(1,2\) have the same exponential. They have different powers of \(t^{-1}\). Using only the exponent at a submaximal vertex would lose the distinction. The argument is specific to the external covariance \eqref{eq:cov}; on a line the three distances among three points already satisfy a linear relation within each fixed ordering.

\section{Positive blocks and mixed tensor invariants}

For now write \(h=h_p\). The quadratic coefficient in \(Y\) defines the self-adjoint block
\begin{equation}\label{eq:B}
 B_\lambda=P_\lambda M_{h^2}P_\lambda\big|_{E_\lambda},
\end{equation}
where \(P_\lambda\) is the spectral projection and \(M_w\) denotes multiplication by \(w\). No such projection is an experimental control.

\begin{lemma}\label{lem:spect}
The spectrum with multiplicity, the mass and the eigenvalue multiset of every \(B_\lambda\) are determined by the mixed data.
\end{lemma}
\begin{proof}
A nonzero \(u\in E_\lambda\) cannot have \(\int h^2u^2=0\), since that would make it vanish on the nonempty open set where \(h\ne0\). Weak unique continuation for elliptic eigenfunctions on a connected smooth manifold gives \(u=0\) \cite{Aron}. In particular \(B_\lambda\) has no zero eigenvalue, even within a highly degenerate eigenspace.

Put only \(Y\) vertices on a simple cycle of length \(r\ge3\) with all edges of frequency \(\mu_\lambda\). Its contraction is \(\tr(B_\lambda^r)\). All slots must be quadratic, so the linear residue is irrelevant to this observable. Lemma~\ref{lem:simple} applies with Wick multiplier \(2^r\). In particular, the triangle coefficient is positive for every actual frequency and cannot occur for a missing frequency. This recovers the set of frequencies in the equality sense of the lemma. The least one is \(m\), because the constant eigenfunction is retained. Thus \(\lambda=\mu_\lambda^2-m^2\) is known. For eigenvalues \(\beta_j>0\) of \(B_\lambda\), repeated by multiplicity, the cycle data give the germ
\[
 \sum_{r\ge3}\tr(B_\lambda^r)z^{r-3}
      =\sum_j\frac{\beta_j^3}{1-\beta_j z}.
\]
Distinct poles give distinct \(\beta_j\), with multiplicities obtained from residues. There are no undetected zero eigenvalues, so this also gives \(d_\lambda=\dim E_\lambda\).
\end{proof}

For clarity, the circle computation in the introduction follows by writing \(\sin^2\theta=(1-\cos2\theta)/2\). In the normalized basis \((\cos n\theta,\sin n\theta)\) the \(h^2\) block is \(\operatorname{diag}(1/4,3/4)\) at \(n=1\) and \(\id/2\) at \(n\ge2\); it is \(1/2\) on constants. The modes of \(h\) itself are \(\pm1\), never a difference \(0\) or \(\pm2n\) within such a block. With spectrum now known, equality of volumes follows, for example, from Weyl's law
\(
 N(\Lambda)\sim (2\pi)^{-d}\omega_d V_M\Lambda^{d/2}.
\)

\subsection{Realizing a general contraction by simple graphs}
Set \(T^{(k)}=T_{h_k}\), with rank \(k\) understood. At a fixed spectral cutoff we require arbitrary complete contractions of products of the entries of these tensors, pairing like colors. The index calculus permits a pairing of two legs of the \emph{same} tensor (a loop), or repeated pairings between two tensors. The actual Wick data have no loops and Lemma~\ref{lem:simple} only isolates simple supports. We remove both difficulties with the observed quadratic blocks. The interpolation by paths has a precedent in the graph connectors of Lov\'asz and Szegedy \cite[proof of Theorem~1.4, Eq.~(6)]{LS}.

For a color \(\lambda\), let \(t_1,\ldots,t_q\) be the distinct positive eigenvalues of \(B_\lambda^2\). Define the known coefficients \(a_{\lambda,j}\) by
\begin{equation}\label{eq:interp}
 1-\prod_{i=1}^{q}(1-t/t_i)=\sum_{j=1}^q a_{\lambda,j}t^j,
 \qquad
 \id_{E_\lambda}=\sum_{j=1}^q a_{\lambda,j}B_\lambda^{2j}.
\end{equation}
There is no term of degree zero. Given an arbitrary color-respecting complete contraction, substitute \eqref{eq:interp} for the identity on each original paired edge. In each term, replace an edge of color \(\lambda\) by a path of that color with \(2j\) fresh \(Y\) vertices. Each uses its two legs and inserts \(B_\lambda\). A loop becomes a cycle of length at least three. Parallel edges acquire distinct internal vertices and hence no length-one pair is repeated. All original vertices are \(O\) slots of the required ranks. We can read the resulting simple graph by Lemma~\ref{lem:simple}. Applying the scalar coefficients from \eqref{eq:interp} to these values recovers the desired contraction. An empty index loop only contributes the already determined \(d_\lambda\).

For instance, on the first nonconstant circle block, \(\id=(160/9)B^2-(256/9)B^4\). To recover the trace of a rank-two tensor insert the corresponding two or four \(Y\) vertices in its self-loop. Both resulting cycles are legal observations (Figure~\ref{fig:padding}). One \(O\) of rank two and one of rank one need not be separated by access to different detectors; the degree at each vertex is prescribed by the simple support. In a general term, \(v\) original vertices and the powers \(j_e\) cost \(v+4\sum_e j_e\) original \(O\) slots after fusion. This counts a term for a specified invariant, not a universal finite number of insertions.

\begin{figure}[htb]
\centering\includegraphics[width=.94\linewidth]{figures/trace-padding.pdf}
\caption{Recovering a trace without observing a self-loop. The filled square is a rank-two slot of \(O\); open circles are bivalent \(Y\) slots. All edges carry the first nonconstant circle color for \(h(\theta)=\sin\theta\). The equality is between contraction values, with Wick multiplicities removed. The left graph is a desired tensor invariant, not an allowed Wick diagram.}
\label{fig:padding}
\end{figure}

\begin{proposition}\label{prop:unitary}
For equal hierarchies there is a single real unitary \(U:L^2(M)\to L^2(N)\) intertwining the Laplacians such that, for \(1\le k\le p\) and all smooth arguments,
\begin{equation}\label{eq:tensors}
 \int_N h'_k(Uf_1)\cdots(Uf_k)
   =\int_M h_k f_1\cdots f_k .
\end{equation}
Each integral here and below uses the corresponding Riemannian volume.
\end{proposition}
\begin{proof}
Identify the finite cutoff eigenspaces of the two models by arbitrary orthonormal bases. The group acting on the finite tuple of restricted tensors is \(\prod_\lambda O(d_\lambda)\) over the cutoff colors. By the first fundamental theorem of real orthogonal invariants their invariant polynomials are spanned by color-matching pair contractions \cite{Weyl,Young}. More explicitly, polarize a monomial in the tensor entries. For each block its tensor-power invariants are spanned by metric pairings; independent block actions take products of these spans. Symmetrization restores the original polynomial. Equality of the contractions just proved is enough since polynomial invariants separate compact orbits: separate two distinct compact orbits by a continuous function on their union, approximate there by polynomials, and average over the group.

There is thus a set of blockwise orthogonal identifications matching all entries up to each cutoff. Choosing one at each cutoff independently does not suffice. In the compact product of \emph{all} blockwise orthogonal identifications, the matching condition up to cutoff specifies a closed nonempty set, since a finite identification extends arbitrarily on higher blocks. These sets are nested. Any point of their intersection defines the desired \(U\) on finite spectral sums and hence on \(L^2\). The spectral Sobolev norms are preserved for all orders, so \(U\) and its inverse preserve \(C^\infty\) continuously. Spectral partial sums converge in this topology on smooth functions. The tensor identities on finite sums therefore extend to \eqref{eq:tensors}. No product of truncated functions was required to remain in the cutoff.
\end{proof}

\section{An algebra on the visible set}\label{sec:algebra}

The constant eigenspaces and the equal volumes give \(U1=\sigma 1\) for some \(\sigma=\pm1\). Put \(J=\sigma U\), so \(J1=1\), and \(b=\sigma^p h'_p\). Filling \(p-3\) slots in the top tensor by the unnormalized function \(1\) gives
\begin{equation}\label{eq:weighted}
 \int_N b(Jf)(Jg)(Jv)=\int_M hfgv .
\end{equation}
Set \(v=1\). Testing against arbitrary \(Jg\) and using unitarity gives \(J M_h=M_bJ\). On the other hand \eqref{eq:weighted}, tested against \(Jv\), gives \(J(hfg)=b(Jf)(Jg)\). Consequently
\begin{equation}\label{eq:localmult}
    b\,\big[J(fg)-(Jf)(Jg)\big]=0 .
\end{equation}
This is a pointwise identity of smooth functions. Cancellation on all of \(N\) would incorrectly assume that the blind region has empty interior. For the related representation of bounded disjointness-preserving maps between \(C_0\) spaces as weighted composition on an open set, see Jeang and Wong \cite[Theorem~2]{JW}.

\begin{lemma}\label{lem:local}
Let \(\Omega=\{h\ne0\}\subset M\), \(\Omega'=\{b\ne0\}\subset N\). There is a diffeomorphism \(\Phi:\Omega'\to\Omega\) such that \(Jf=f\circ\Phi\) on \(\Omega'\) for every \(f\in C^\infty(M)\). It is a local Riemannian isometry.
\end{lemma}
\begin{proof}
Fix \(y\in\Omega'\). The linear functional \(\chi_y(f)=(Jf)(y)\) on \(C^\infty(M,\R)\) satisfies \(\chi_y(1)=1\) and is multiplicative by \eqref{eq:localmult}. Its kernel has a common zero: otherwise compactness would give finitely many functions \(f_i\) in the kernel with \(\sum_i f_i^2>0\) everywhere. That sum would be invertible in the algebra and would also lie in the kernel, contradicting \(\chi_y(1)=1\). At any common zero \(x\), the function \(f-\chi_y(f)1\) vanishes for every \(f\). Thus \((Jf)(y)=f(x)\). Smooth functions separate points, so \(x=\Phi(y)\) is unique. Applying \(J M_h=M_bJ\) to \(1\) gives \(Jh=b\); hence \(h(\Phi(y))=b(y)\ne0\), and \(\Phi(y)\in\Omega\).

By symmetry, the same weighted identities with \(J^{-1}\) and \(b,h\) interchanged give an evaluation map \(\Psi:\Omega\to\Omega'\). Applying \(J^{-1}J\) and \(JJ^{-1}\) to global smooth functions shows, since those functions separate points on each manifold, that \(\Phi,\Psi\) are inverse. Given an open neighborhood of \(\Phi(y)\), choose a smooth cutoff supported in it and nonzero at \(\Phi(y)\). Its composition with \(\Phi\) is smooth and remains nonzero near \(y\), proving continuity. Local coordinates multiplied by cutoffs then show that \(\Phi\) is smooth, and likewise its inverse.

Finally \(J\) intertwines the Laplacians. Apply the formula locally to \(f,g,\Delta f,\Delta g\) and their products, using
\(2\langle\nabla f,\nabla g\rangle=f\Delta g+g\Delta f-\Delta(fg)\).
Preservation of this form for all test functions identifies the metric on the two open sets.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
A local isometry alone does not determine the complement of its domain. Choose a nonempty small connected open set \(D'\) compactly contained in \(\Omega'\) and let \(D=\Phi(D')\). For any orthonormal eigenbasis \(e_i\) on \(M\), \(Je_i\) gives an orthonormal eigenbasis on \(N\) at the same eigenvalues, including multiplicities. On \(D'\), \((Je_i)(y)=e_i(\Phi(y))\) for \emph{every} \(i\), by Lemma~\ref{lem:local}. This is equivalent local spectral data in the sense of \cite[Definition 6.1]{KLLY}. That definition uses volume-normalized measures, so multiply both orthonormal bases by the same \(\sqrt{V_M}\). The common dimension is already fixed by \eqref{eq:dim}; compactness lets us choose a common diameter bound and absolute sectional curvature bound for this pair. Both normalized manifolds thus lie in the same admissible class. Theorem~6.2 of \cite{KLLY} gives a global isometry \(F:N\to M\) extending \(\Phi|_{D'}\). For smooth manifolds the metric isometry is Riemannian. This is the imported global uniqueness input.

On each eigenspace \((J-F^*)e_i\) is an eigenfunction on \(N\) vanishing throughout \(D'\); unique continuation gives \(Je_i=F^*e_i\) everywhere. Density yields \(J=F^*\). In \eqref{eq:tensors} now substitute \(U=\sigma F^*\) and take all but one argument equal to \(1\). Pairing against the remaining arbitrary smooth function gives \(h'_k=\sigma^k F^*h_k\), including on the blind region of the top coefficient. Lemma~\ref{lem:spect} supplied the common mass and the one-point functions supplied the offset. Conversely, change variables by \(F\) in each internal integral and multiply the field by \(\sigma\). Every Wick contraction uses an even total number of legs, so the covariance and every moment remain unchanged.
\end{proof}

\begin{corollary}\label{cor:open}
The same equivalence follows if for every order the two hierarchies agree on some nonempty open subset of its separated external configurations. In particular one can prescribe any fixed minimum distance \(\rho>0\) and compare all configurations with every distance greater than \(\rho\).
\end{corollary}
\begin{proof}
At any separated real configuration each distance has a local holomorphic square-root branch in the complexified coordinates with strictly positive real part. The eigenfunction polynomial bounds and exponential spectral tails used for \eqref{eq:rates} give locally normal convergence on a sufficiently small complex neighborhood. Thus the moment is real analytic on the connected configuration space. Equality propagates at each order and Theorem~\ref{thm:main} applies.
\end{proof}
There must be an open set at \emph{every} order. With a fixed minimum separation a fixed bounded aperture cannot hold arbitrarily many external positions. This extension to open sets also uses exact analytic continuation; it supplies no bound on the propagation of errors.

\section{Strictly positive cubic gain without pair fusion}\label{sec:positive}

There is a useful distinction between continuing data to short distances and never using short distances at all. For a positive cubic gain we can work solely with dilations \(tz\) as \(t\to\infty\), at the price of treating the lower-order functions as nuisance parameters in this argument.

\begin{proposition}\label{prop:pos}
Suppose \(p=3\), \(m>0\) is known, \(h=h_3>0\) everywhere, and \(h_2,h_1\) are arbitrary smooth real functions. If the centered hierarchies agree at every order for configurations of minimum separation greater than \(\rho>0\), the geometry and positive gain agree up to an isometry. This conclusion has a proof using no fusion and no analytic continuation to smaller distances.
\end{proposition}
\begin{proof}
Work with the rank-three tensor \(S=T_h\). Lemma~\ref{lem:simple} on simple cubic graphs uses only \(O\), and only at sufficiently large \(t\). Indeed its frequency separation proof already works on a dilation tail. Since each vertex has three distinct neighbors, no lower-rank term can occur on that support. Let \(e_0=V_M^{-1/2}\), \(s=S(e_0,e_0,e_0)>0\), and
\[
  D_\lambda=V_M^{-1/2}P_\lambda M_hP_\lambda\big|_{E_\lambda}.
\]
These matrices are positive definite. On the complete graph on four vertices the all-zero spectral color (frequency \(m\)) has contraction \(s^4\), which determines \(s\). Give a triangle color \(\lambda\) and its three spokes color \(0\). Its contraction is \(s\tr D_\lambda^3>0\), so every frequency is found. For \(r\ge3\) take two disjoint \(r\)-cycles and add edges between corresponding vertices. Color the first cycle by \(\lambda\) and every other edge by \(0\). The contraction is \(s^r\tr D_\lambda^r\); the pole argument in Lemma~\ref{lem:spect} recovers multiplicities and the positive block eigenvalues. Weyl's law supplies volume (and dimension).

To recover all colored contractions of \(S\) without a bivalent observable, replace every edge by an equal-color path with \(2j_e\ge2\) fresh vertices, using \eqref{eq:interp} for \(D_\lambda\) instead of \(B_\lambda\). Attach to every fresh vertex one zero-colored edge to turn it into a cubic vertex. The attachment can be chosen as a simple perfect matching avoiding all edges already in the paths. To see this, split the fresh vertices into their alternating parity classes along each path, of equal total size \(R=\sum_e j_e\). Each vertex forbids at most two partners in the opposite class. For \(R\ge4\) the allowed bipartite graph has minimum degree at least \(R/2\) and satisfies Hall's condition: a nonempty set of size at most \(R/2\) has at least \(R/2\) neighbors; a larger set cannot miss any opposite vertex. A nonempty cubic contraction has at least two vertices and at least three edges, so the only smaller possibility is \(R=3\), three distinct edge positions padded once. Matching their three pairs cyclically avoids every forbidden pair. Loops and parallel edges of the original graph already have fresh disjoint interiors. The expanded graph is simple and cubic. The added zero edges sum only the unique constant index, making the transmission along each padded path \(D_\lambda^{2j_e}\). Interpolation now recovers the original contraction.

Apply the compact-orbit and nested-cutoff argument of Proposition~\ref{prop:unitary} to \(S\) alone. Positivity of \(s,s'\) forces the matched zero eigenfunction to have positive sign. The unitary is unital and \eqref{eq:localmult} holds with \(b=h'>0\). Global cancellation gives multiplicativity on all smooth functions. The character and Laplacian arguments of Lemma~\ref{lem:local} therefore give a global isometry, and applying \(J M_h=M_{h'}J\) to \(1\) recovers \(h'\). No assertion about identification of \(h_2,h_1\) was needed in this proof.
\end{proof}
For \(h=1\), each \(D_\lambda\) is a scalar matrix, and one padding pair per edge suffices. A cubic contraction on \(v\) original vertices has \(3v/2\) edges. Its simple cubic completion uses \(4v\) original insertions, whereas a bivalent completion implemented by pair fusion uses \(7v\). These are costs for a given contraction, not detection thresholds for a general manifold. A six-insertion threshold for specific flat tori belongs to a different, finite comparison \cite{flat}.

\section{What positivity does not control}

\begin{proposition}[A cap-supported gain]\label{prop:cap}
On the unit round \(S^2\), suppose \(h\not\equiv0\) is smooth, vanishes outside a north polar cap of angular radius \(\theta_0<\pi/2\), and \(\|h\|_\infty\le H\). On the spherical harmonics of degree \(\ell\ge1\) write \(B_\ell\) for \eqref{eq:B}. Then
\begin{align}
 0<\lambda_{\min}(B_\ell)&\le H^2(1-\cos\theta_0)\sin^{2\ell}(\theta_0)
       \frac{\Gamma(\ell+3/2)}{\sqrt{\pi}\,\Gamma(\ell+1)},\label{eq:cap}\\
 \lambda_{\max}(B_\ell)&\ge \|h\|_2^2/(4\pi).\notag
\end{align}
In particular the condition numbers grow at least exponentially in \(\ell\) for this fixed manifold and fixed detector.
\end{proposition}
\begin{proof}
Use the real highest-weight harmonic \(\sin^\ell\theta\cos(\ell\varphi)\) as a test vector for the minimum Rayleigh quotient. In the numerator replace \(h^2\) by \(H^2\) times the cap indicator. The azimuthal integral cancels and the remaining numerator is at most \(H^2(1-\cos\theta_0)\sin^{2\ell}\theta_0\). The denominator is
\(\int_0^\pi\sin^{2\ell+1}\theta\,d\theta
=\sqrt{\pi}\Gamma(\ell+1)/\Gamma(\ell+3/2)\).
Strict positivity follows from Lemma~\ref{lem:spect}. The diagonal kernel of the degree-\(\ell\) projector is constant by rotational symmetry and has integral \(2\ell+1\). The mean eigenvalue of \(B_\ell\) is therefore \(\|h\|_2^2/(4\pi)\), proving the second inequality. The gamma ratio is \(O(\sqrt{\ell})\) and \(\sin\theta_0<1\).
\end{proof}

Laurent and L\'eautaud \cite[\S3.1, Lemma~3.2]{LL} give a sharper cap-mass asymptotic for the same highest-weight spherical harmonic. Here its concentration bounds the smallest eigenvalue of the detector block. At \(\theta_0=\pi/6\) and \(H=1\), the upper bounds for the minimum eigenvalue are about \(3.13\cdot10^{-13}\) at \(\ell=20\) and \(4.25\cdot10^{-31}\) at \(\ell=50\). Figure~\ref{fig:cap} shows six evaluations of the bound, not measured eigenvalues. They rule out cutoff-independent conditioning of this block inversion, not every possible estimator using the full hierarchy.

\begin{figure}[htb]
\centering\includegraphics[width=.94\linewidth]{figures/cap-bound.pdf}
\caption{A small upper bound is compatible with strict positivity. For the north polar cap of radius \(\pi/6\) on the unit sphere and \(\|h\|_\infty\le1\), each point gives the logarithm of the upper bound in \eqref{eq:cap}. Labels give the bounds themselves; these are not estimates of particular block eigenvalues.}
\label{fig:cap}
\end{figure}

\FloatBarrier
\subsection{A check on the residue}
For a circle of circumference \(1\), let \(m=1\), write \(u=2\pi y\), and take
\[
 h=\sin u+0.2\cos(2u),\quad
 q=0.7+0.4\cos u+0.15\sin(2u),\quad a=0.6+0.2\sin u .
\]
Set \(h_p=h,\ h_1=a,\ h_k=q\) for \(2\le k<p\). Here \(\int h=0\) and \(\int h^2=0.52\). Place a spectator \(0.7\) from the midpoint in a direction perpendicular to the fusing pair. For degrees \(k_1,k_2,k_3\), each edge multiplicity is \(n_{ij}=(k_i+k_j-k_l)/2\) for \(\{i,j,l\}=\{1,2,3\}\). Include every triple with all \(n_{ij}\) nonnegative integral and connected support. Each carries the Wick multiplier \(\prod_i k_i!/\prod_{i<j}n_{ij}!\). The Fourier sums use coefficients
\(\exp[-r\sqrt{1+4\pi^2n^2}]/(4\pi r)\).
The calculation includes every allowed Wick degree triple; it does not take selected graph values as data. Fourier sums are truncated: the remaining loop index runs from \(-P\) to \(P\), with \(P=96\) for \(p=3\) and \(P=80\) for \(p=4,5\). A kernel at distance \(r\) is cut off at \(|n|\le\lceil35/(2\pi r)\rceil+P+8\) before convolution.

\begin{center}
\begin{minipage}{.96\linewidth}
\captionsetup{hypcap=false}\captionof{table}{The finest separation, \(r=0.000625\), in the circle control. The mixed prediction retains the linear residue.}\label{tab:ratios}
\vspace{5pt}\centering\small
\begin{tabular}{@{}ccc@{}}
\toprule
Degree & Fused three-point / mixed prediction & Centered two-point / leading term\\
\midrule
3 & 1.00003837 & 1.00000085\\
4 & 1.00001856 & 0.99999865\\
5 & 1.00000954 & 0.99999695\\
\bottomrule
\end{tabular}
\end{minipage}
\end{center}
Table~\ref{tab:ratios} gives the endpoint of the comparison; Figure~\ref{fig:fusion} shows its dependence on pair separation. The middle column uses the left side of \eqref{eq:fuse} with a single \(O\) spectator divided by \(\langle YO\rangle\) at the fixed midpoint distance. The right column uses the centered two-point function (equivalently, \(c=0\)) divided by the leading asymptote in \eqref{eq:dim}. For \(p=3\) the mixed prediction is \(0.00238436524\), of which about \(0.00006173497\) comes from the linear residue. Dropping the residue instead gives a ratio \(1.02661916\). The calculation uses truncated Fourier convolutions. Suppression of individual omitted kernel coefficients is not a certified bound on the total numerical error.

\begin{figure}[htb]
\centering\includegraphics[width=.94\linewidth]{figures/fusion-ratios.pdf}
\caption{The circle control distinguishes the two fusion predictions. Points show the normalized three-point function divided by its mixed prediction, minus one, as the pair approaches from left to right. The comparison marked by diamonds omits the linear residue from the cubic prediction only. Lines join the sampled separations; they are not fits. These truncated Fourier sums have no certified total-error bound.}
\label{fig:fusion}
\end{figure}

\FloatBarrier
\subsection{Limits of the experiment}
Uniform linear and quadratic probes cannot support a universal result of this form. Indeed \(\int\phi\) selects only the constant eigenfunction, while \(\int{:}\phi^2{:}\) has tensor the identity. All joint Wick pairings of these probes depend only on the spectrum with multiplicity and volume. An isospectral nonisometric pair consequently has identical data. This argument does not rule out information from particular nonuniform quadratic weights.

If \(M\) is disconnected, an entire component with all weights zero is invisible. The open-set unique continuation used in Lemma~\ref{lem:spect} is also not a consequence of mere connectedness for an arbitrary discrete model: on the three-vertex path the Laplace eigenvector \((1,0,-1)\) vanishes at the middle site. Removing the constant mode, an unknown top degree and a general nonpolynomial response are not treated. Nor do these results address finite data, nonlinear field dynamics or renormalization of a physical detector. The resources used here are a locally polynomial response \emph{before} integration, the full separated hierarchy and its exact dependence on three-dimensional external positions.

\section*{AI disclosure}
Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. Astra models and generative AI assisted with mathematical derivations, literature analysis, critique, figures, and manuscript preparation. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}